\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Conditional versus Attempted Energy in Rare Spacelike Quadrature Preparation\\[3pt]{\large A fixed noncommuting oscillator extension}}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\ \texttt{teller.lin@outlook.com}\\ \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{27 December 2026 (Revision 3: AI and citation clarification)}
\begin{document}
\maketitle
\begin{abstract}
A selective operation in one spacelike region can change conditional
expectations in a remote region, whereas a local unitary leaves every
remote observable unchanged. We quantify this distinction in the
massive free Klein--Gordon vacuum on two fixed double cones in
$1+1$ dimensions. The local instrument is a smooth positive binary
Kraus filter of one fixed smeared quadrature; the remote witness is
a bounded sine of its translated quadrature. We derive the exact
full-Fock Hamiltonian form of both branches and two different sharp
energy--probability resource laws. A fixed ceiling $E_*$ on normalized
accepted energy implies optimal bias asymptotic to
$2\beta e^{-\beta^2/2}\sqrt{E_*/\varepsilon}\,\rho_R$ even for arbitrarily
rare acceptance, with $\rho_R$ the exact vacuum covariance and
$\varepsilon$ the normalized one-particle energy. Under the weaker
nonselective mean-energy ceiling the optimum is instead asymptotic to
$e^{-\beta^2/2}\sin(\min\{\beta\rho_R\sqrt{2\log(1/p)},\pi/2\})$
in relative error along every joint path of separation $R\to\infty$
and acceptance probability $p\to0$. The attaining filters are bounded,
smooth, and tuned to exact $p$; their attempted energy tends to zero,
while their conditional accepted energy diverges. The onset of
order-one conditional bias requires logarithmic rarity of order
$\rho_R^{-2}\asymp R e^{2mR}$ or larger. The nonselective remote state
is exactly unchanged in both cases. Neither law concerns arbitrary
local operations, a full remote-state norm, or a microscopic
apparatus-energy budget.

For a fixed time-even smear, Revision 2 constructs a conjugate
local field quadrature $P$ and proves a third sharp law for all
bounded effects on the resulting single canonical mode. The mode
is strictly mixed, with $\nu=\sqrt{\operatorname{Var}P}>1/2$.
Writing $s=1-1/(4\nu^2)$ and
$\lambda=\log[(\nu+1/2)/(\nu-1/2)]$, the clipped-sine phase is
enhanced by the exact factor $G_\nu=(\nu\lambda s)^{-1/2}>1$.
A thermal purification gives an all-effect number-edge converse;
finite-rank exact-probability effects attain the upper in relative
error on every joint path, with both actual L\"uders branch
energies finite and attempted field energy tending to zero.
The logarithmic rarity order is unchanged. This law is valid
also under a fixed positive attempted-energy ceiling.

Revision 3 treats the remaining fixed accepted-energy contract
for the same oscillator. For every fixed $E_0>0$, the optimal
sine bias is asymptotic to
$\beta e^{-\beta^2/2}\rho_R V(E_0)$ along every joint path
$R\to\infty$, $p\to0$. Here $V(E_0)$ is a compact
positive-filter variational maximum with the actual field
Hamiltonian form and satisfies
$V(E_0)>2\sqrt{E_0/\varepsilon}$. A positive momentum-square
perturbation lowers the true energy at fixed leading moment;
finite positive blocks realize the strict gain at exact small
$p$ with both L\"uders branch form energies finite.
Thus a fixed accepted cap prevents rarity from beating clustering,
but a strict coefficient advantage survives. The new result
uses the massive model only. All oscillator results concern
one fixed physical oscillator, not the full local algebra,
an apparatus-energy bound or a signalling device.
\end{abstract}

\noindent\textit{Revision structure.} Sections 1--5 reproduce the
commuting-quadrature model, results and proofs from Revision~1 of this manuscript. They are reproduced in full; references there to the instrument class and
its constructions concern that original class. Sections 6--11
give the extension for the same geometry and target with a fixed
time-even smear and the unrestricted or attempted-energy
contracts. Section~\ref{sec:fixedaccepted} adds the fixed
accepted-energy contract for that same oscillator.
The original commuting accepted-energy theorem is retained.

\section{Question and fixed physical model}
The possibility of remote preparation in relativistic quantum
field theory is motivated in part by Reeh--Schlieder cyclicity.
Constructive protocols with superoscillatory controls quantify
success probability versus state fidelity \cite{bkr}. Local measurement
theory distinguishes selective updates from nonselective dynamics
\cite{fv,jubb}; quantum energy extraction uses further conditioned
controls and communication \cite{hotta}. A Hilbert-space approximation
or a small probability of success alone does not bound the actual
field energy on the accepted branch. We therefore compare two explicit
energy contracts in \emph{one and the same} local instrument class.

Use units $\hbar=c=1$, mass $m>0$, fixed $r>0$,
\[
 A=\{(t,x):|t|+|x|<r\},\qquad B_R=A+(0,R),\quad R>2r .
\]
Fix real nonnegative nonzero $f\in C_c^\infty(A)$,
$f_R(t,x)=f(t,x-R)$, and $\beta>0$, all independent of $R$.
For instance use a product of smooth bumps supported in
$|t|,|x|<r/4$. Put $\omega(k)=\sqrt{k^2+m^2}$ and
$\widehat f(\omega,k)=\int f(t,x)e^{i(\omega t-kx)}\,dt\,dx$.
The conventional CCR free field normalization gives
\[
 v=\int\frac{|\widehat f(\omega(k),k)|^2}{4\pi\omega(k)}\,dk,\qquad
 \varepsilon=\frac1v\int\frac{|\widehat f(\omega(k),k)|^2}{4\pi}\,dk .
\]
The integrals are finite by smooth compact support and $m>0$;
the variance $v$ is strictly positive by the spacelike covariance
calculation below. Define
\[
 X=\phi(f)/\sqrt v,\quad Y_R=\phi(f_R)/\sqrt v,\quad
 \rho_R=\langle\Omega,XY_R\Omega\rangle,\qquad W_R=\sin(\beta Y_R).
\]
The mass-shell creation vector of $X$ has unit norm and energy
$\varepsilon\ge m$. Spacelike commutativity of all Weyl exponentials
of these two quadratures implies strong commutation of their spectral
measures. Their joint vacuum law is exactly centered bivariate
Gaussian of unit variances and covariance $\rho_R$, not a Gaussian
approximation to arbitrary local quantum operations.

At spacelike invariant distance $s>0$ the Wightman function in these
conventions is $K_0(ms)/(2\pi)$. Indeed at equal times the Laplace
representation of $(k^2+m^2)^{-1/2}$ followed by Gaussian Fourier
integration gives this Bessel kernel; Lorentz invariance gives the
spacelike extension. For $d=R+x'-x$ and $\tau=t'-t$,
$s=\sqrt{d^2-\tau^2}=R+x'-x+O(1/R)$ uniformly on the supports.
Consequently the exact covariance is strictly positive (and
Cauchy--Schwarz implies $v>0$), and
\begin{equation}\label{eq:cluster}
 \begin{aligned}
 \rho_R&=C_f\frac{e^{-mR}}{\sqrt{mR}}\bigl(1+O(R^{-1})\bigr),\\
 C_f&=\frac{\sqrt{\pi/2}}{2\pi v}
 \left(\int f(t,x)e^{mx}\,dt\,dx\right)
 \left(\int f(t,x)e^{-mx}\,dt\,dx\right)>0 .
 \end{aligned}
\end{equation}
Here the positive Bessel asymptotic follows from
$K_0(z)=\int_0^\infty e^{-z\cosh t}\,dt$ by Laplace expansion.
The relative error from the fixed supports is uniform.
In particular $0<\rho_R<1$ for all sufficiently large $R$.

\section{Actual local instrument, energy and exact response}
Let $\gamma$ denote the standard normal measure. The binary Kraus
operators in the actual local algebra are
\[
 K_+=k(X),\quad K_-=\ell(X),\quad
 0\le k\le1,\quad \ell=\sqrt{1-k^2}.
\]
The real functions are taken smooth with both Kraus vectors in the
form domain of $H=d\Gamma(\omega)$, the full normal-ordered Hamiltonian.
All constructions below satisfy $k\le1/2$ and are genuinely smooth.
The bounded affiliated-field spectral functions are local. The
two-by-two matrix of functions $\left(\begin{smallmatrix}k&-\ell\\
\ell&k\end{smallmatrix}\right)$ is a local unitary dilation with
a local binary pointer initially in its first state. This is an
algebraic local instrument; we do not claim a controlled finite-time
interaction realizing it in a specific probe-field apparatus.

\begin{lemma}\label{lem:energy}
For $F\in L^2(\gamma)$, the actual positive Hamiltonian form on
$F(X)\Omega$ equals, possibly with value infinity,
\[
 \|H^{1/2}F(X)\Omega\|^2=\varepsilon\int |F'|^2\,d\gamma ,
\]
where the right is the closed Gaussian Sobolev form.
\end{lemma}
\begin{proof}
Let $u$ be the normalized one-particle vector of $X$.
With normalized probabilists' Hermite polynomials $h_n$,
the normal ordered generating function
$e^{tX-t^2/2}\Omega=e^{t a^\dagger(u)}\Omega$
shows $h_n(X)\Omega=u^{\otimes n}$. The particle-number sectors
are orthogonal and the actual $H$ form on $u^{\otimes n}$
equals $n\varepsilon$ (irrespective of whether $u$ is an
eigenvector of $\omega$). For the Hermite coefficients $c_n$
of $F$, the direct-sum positive form is
$\varepsilon\sum_n n|c_n|^2$. Gaussian integration by parts
gives $\langle F',h_j\rangle=\sqrt{j+1}\,c_{j+1}$, and Parseval
identifies this with the derivative norm. Conversely finite
weighted coefficient sum gives convergence of both polynomials
and their derivatives in $L^2(\gamma)$; closedness of the weak
derivative gives the asserted form domain. The equality concerns
the full field Hamiltonian, not an assumed invariant oscillator.
\end{proof}

Write $p=\int k^2\,d\gamma\in(0,1)$. The normalized conditional
energy and nonselective mean energy are
\begin{equation}\label{eq:energy}
 E_+=\frac{\varepsilon}{p}\int|k'|^2\,d\gamma,\qquad
 E_-=\frac{\varepsilon}{1-p}\int|\ell'|^2\,d\gamma,\qquad
 E_{\rm av}=pE_++(1-p)E_- .
\end{equation}
In particular a sharp discontinuous threshold projector does not
belong to the form domain of this instrument: its derivative is a
delta at a point of nonzero Gaussian density. An energy estimate
for a different Kraus instrument with that effect is not implied.

Let $\mathcal Q(dx)=k(x)^2\,d\gamma(x)/p$. Exact conditional Gaussian
regression gives, with $h=\beta\rho_R$ and
$A_R=e^{-\beta^2(1-\rho_R^2)/2}$,
\begin{equation}\label{eq:response}
 |\langle W_R\rangle_+|=A_R\left|\int\sin(hx)\,d\mathcal Q(x)\right|.
\end{equation}
The vacuum sine mean is zero. The probability bias of the binary
effect $(I+W_R)/2$ is half this expectation bias; no square root
of success probability enters. For every bounded $B_R$-local
observable $O$, locality implies $\sum_\pm K_\pm^\dagger O K_\pm=O$.
Thus the remote nonselective state is exactly unchanged, as it
would be under any local unitary. The conditioning flag is needed
to see the changed distribution, and is not available spacelike
by this calculation.

\section{Conditional energy: rarity cannot beat clustering}
Let $S_R^{\rm cond}(p,E_*)$ be the supremum of the absolute bias
over these instruments with exact $p$ and $E_+\le E_*$.

\begin{theorem}\label{th:conditional}
For fixed $E_*>0$ and every joint path $R\to\infty$, $p\to0$,
\[
 S_R^{\rm cond}(p,E_*)\sim
 2\beta e^{-\beta^2/2}\sqrt{E_*/\varepsilon}\,\rho_R.
\]
The same asymptotic holds if one imposes $E_-\le E_*$ also.
\end{theorem}
\begin{proof}
Put $a=\sqrt{E_*/\varepsilon}$, $D=\int |k'|^2d\gamma/p\le a^2$,
$\mu=\int x\,d\mathcal Q$, and $t^2=\int x^2\,d\mathcal Q$.
Integration by parts in the Gaussian measure gives
\[
 \mu=2p^{-1}\int kk'\,d\gamma,\quad |\mu|\le2a,\qquad
 t^2=1+2p^{-1}\int xkk'\,d\gamma\le1+2at .
\]
These identities can be justified by cutoffs; all $x$ moments
exist at each positive $p$ since $k$ is bounded. Thus
$t\le a+\sqrt{1+a^2}$ uniformly in $p$. The bound
$|\sin z-z|\le z^2/2$ and \eqref{eq:response} give the
uniform expansion
$\langle W_R\rangle_+=\beta e^{-\beta^2/2}\rho_R\mu+O(\rho_R^2)$.
In particular no uncontrolled division by $p$ occurs.

For the lower bound use the actual saturated exponential tilt
\[
 k_s(x)=\frac{s e^{ax}}{\sqrt{1+4s^2e^{2ax}}},\qquad s>0,\qquad
 \ell_s=\sqrt{1-k_s^2}.
\]
Its values are strictly below $1/2$, and
$k_s'=a k_s/(1+4s^2 e^{2ax})$ so $E_+\le E_*$.
The success probability $p(s)=\int k_s^2d\gamma$ increases
continuously and strictly from zero to $1/4$, by dominated
convergence. Set its exact inverse at the prescribed $p<1/4$.
Also $|\ell_s'|^2=k_s^2|k_s'|^2/(1-k_s^2)\le|k_s'|^2/3$;
its normalized energy is at most $E_*p/[3(1-p)]<E_*/9$.
The tilted density $k_s^2/s^2$ tends pointwise to $e^{2ax}$
and is dominated by that integrable Gaussian weight, also when
multiplied by $|x|$ or $x^2$. Thus as $p\to0$ its normalized
first moment tends to $2a$. The uniform expansion proved above
gives the matching coefficient on every joint path, and the
same lower construction satisfies the rejection cap.
\end{proof}

\section{Attempted mean energy: a different phase curve}
The previous cap is not interchangeable with an average over
all trials. Define $S_R^{\rm av}(p,E_*)$ by exact $p$ and
only $E_{\rm av}\le E_*$ (no separate branch cap).
Let $L=\sqrt{2\log(1/p)}$ and $F(z)=\sin(\min\{z,\pi/2\})$
for $z\ge0$.

\begin{theorem}\label{th:average}
For every fixed $E_*>0$ and all sufficiently large $R,L$, uniformly
in the simultaneous low-$h$ regime,
\[
 A_R[F(hL)-2h]\le S_R^{\rm av}(p,E_*)\le
 A_R\min\{1,F(hL)+\sqrt{2/\pi}\,h/L^2\}.
\]
In particular for every path $R\to\infty$, $p\to0$,
including paths with oscillating $hL$ or $hL\to0$,
\[
 \frac{S_R^{\rm av}(p,E_*)}
 {e^{-\beta^2/2}\sin(\min\{\beta\rho_R\sqrt{2\log(1/p)},\pi/2\})}
 \longrightarrow1 .
\]
There exists an attaining family whose actual $E_{\rm av}\to0$,
$E_-\to0$, and $E_+\to\infty$.
\end{theorem}

\begin{proof}
The density of $\mathcal Q$ relative to $\gamma$ is at most $1/p$.
Let $\varphi(x)=e^{-x^2/2}/\sqrt{2\pi}$ and $\overline\Phi$
the standard normal upper tail. The exact identity
$\varphi(L)=p/\sqrt{2\pi}$ and the Mills bound
$\overline\Phi(x)\le\varphi(x)/x$ give
\[
 \int(|x|-L)_+\,d\mathcal Q
 \le\frac2p\int_L^\infty\overline\Phi(t)\,dt
 \le\frac{2\varphi(L)}{p L^2}=\frac{\sqrt{2/\pi}}{L^2}.
\]
Because $F$ is nondecreasing and 1-Lipschitz, the envelope
$|\sin(hx)|\le F(h|x|)\le F(hL)+h(|x|-L)_+$
yields the upper half, with the global cap 1.
It uses neither the energy ceiling nor an expansion near the
sine maximum, so holds for every filter regardless of sine oscillations.

For attainability choose a fixed smooth nonzero bump
$b\in C_c^\infty(-1,1)$ with $0\le b\le1$, for example
$b(y)=\exp(1-1/(1-y^2))$ for $|y|<1$ and zero elsewhere. Set
\[
 \begin{gathered}
 x_0=\min\{L-1,\pi/(2h)\},\quad w=(1+x_0)^{-1},\\
 q=\int b((x-x_0)/w)^2\,d\gamma(x),\quad
 k(x)=\sqrt{p/q}\ b((x-x_0)/w).
 \end{gathered}
\]
This variable localization is in the scalar quadrature, not a
shrinking spatial region. Let
$G(y)=\exp(-x_0wy-w^2y^2/2)$, $I_j=\int_{-1}^1G(y)|b^{(j)}(y)|^2dy$
for $j=0,1$. Because $x_0w\le1$ and $w\le1$, we have
$e^{-3/2}\le G\le e$. Writing $B_j=\int |b^{(j)}|^2dy>0$,
\[
 \frac qp=\frac{w I_0}{\sqrt{2\pi}}\,
 e^{(L^2-x_0^2)/2}
 \ge \frac{e^{-3/2}B_0}{\sqrt{2\pi}(1+L)}e^{L-1/2}\to\infty .
\]
This estimate is uniform over all $h>0$ with $L>2$ and $x_0>0$.
The setback $L-1$ ensures a reserve even at $hL=\pi/2$.
Eventually $q\ge4p$, hence $k\le1/2$, $\ell=\sqrt{1-k^2}$ is
smooth and both branches lie in the form domain.
The success probability is exactly $p$, and the resulting
accepted law is supported in $[x_0-w,x_0+w]$.

The actual form-energy calculation is equally important.
With $J=\int |k'|^2d\gamma$,
\[
 J/p=w^{-2} I_1/I_0,\qquad
 \int|\ell'|^2d\gamma\le J/3.
\]
The ratio $I_1/I_0$ lies between two strictly positive constants
independent of $h,L$. Consequently
\[
 E_+\asymp\varepsilon (1+x_0)^2,\quad
 E_-\le\frac{\varepsilon J}{3(1-p)},\quad
 E_{\rm av}\le\tfrac43\varepsilon J
 \le C\varepsilon p(1+L)^2\longrightarrow0 .
\]
Both $L$ and $1/h$ diverge, so $x_0\to\infty$ on every joint path:
the normalized accepted energy really diverges for this construction,
while rejected energy tends to zero. All branch vectors have finite
energy at each finite $R,p$, and the averaged cap is eventually met
for every fixed positive $E_*$. This is not a bound on the optimal
conditional energy needed for every possible near-optimal filter.

On the support of the accepted law, Lipschitz continuity gives
$\int\sin(hx)d\mathcal Q\ge\sin(hx_0)-hw$.
The difference between $\min\{hL,\pi/2\}$ and $hx_0$ is at most $h$.
Thus this actual admissible pair gives $F(hL)-2h$.
Relative error at a vanishing signal is checked separately:
for $0<hL\le\pi/2$, $F(hL)\ge2hL/\pi$, so the ratio to
$A_RF(hL)$ is between $1-\pi/L$ and
$1+(\pi/2)\sqrt{2/\pi}/L^3$. For $hL\ge\pi/2$, it is between
$1-2h$ and $1$. Since $A_R/e^{-\beta^2/2}\to1$, this proves
the claimed multiplicative asymptotic along every path.
\end{proof}

\section{The phase boundary and its interpretation}
Set $T=\log(1/p)$. The two theorems have qualitatively different
long-distance conclusions in exactly one physical instrument
class. A uniform ceiling on normalized accepted energy makes
the optimal bias vanish at the vacuum correlation scale regardless
of rarity. Under the attempted-energy cap the optimal bias has
nonzero limiting scale once $\rho_R^2 T$ stays bounded below
by a positive constant. If $\rho_R^2 T\to c>0$ its limit is
\[
 e^{-\beta^2/2}\sin\bigl(\min\{\beta\sqrt{2c},\pi/2\}\bigr).
\]
It saturates at $e^{-\beta^2/2}$ for $c\ge\pi^2/(8\beta^2)$
or $c\to\infty$. When $\rho_R^2 T\to0$ the bias is asymptotic
to $\beta e^{-\beta^2/2}\rho_R\sqrt{2T}$. In view of
\eqref{eq:cluster}, $T$ at onset has order
$(mR)e^{2mR}/C_f^2$, an exceedingly rare success requirement.
Larger $T$ is also allowed; this is an onset scale, not an
upper bound on the required rarity. For oscillating paths
the relative phase formula still holds, not necessarily a limit.
The finite-resource contrast therefore depends crucially on
whether the conditioning denominator is included in the energy cap.

Local quantum measurement and remote preparation frameworks
\cite{bkr,fv,jubb} are compatible with this distinction.
We have optimized one explicitly specified observable and
instrument class to isolate the energy-accounting issue. We
neither generalize Reeh--Schlieder approximation to a universal
energy theorem nor claim that arbitrary noncommuting local
operations obey the scalar Gaussian envelope. A bound on
mean free-field energy alone is not a hard particle/energy cutoff
or a bound on the control precision or a physical detection apparatus.
The resource for obtaining the flag and comparing records is
not free faster-than-light communication: the unconditioned
remote state stays exactly the vacuum restriction.
The analytic matching constructions concern the declared smooth
local algebraic dilation and its actual Hamiltonian form.
No exact finite-$p$ optimizer or arbitrary remote-state norm is
asserted.

\section{A fixed noncommuting physical oscillator}\label{sec:osc}
We now enlarge only the operated algebra, not the spacetime
geometry, mass, or target. Sections 1--5 concern the commuting
quadrature filters of Revision~1 of this same manuscript, with the complete definitions and proofs retained in Sections 1--5. For the enlargement,
choose once and for all an allowed $f$ which is also even in $t$.
The same $X$, $Y_R$, $W_R$, $\rho_R$ and energy $H$ are used.
No shape, support, or mode is varied with $R$ or $p$. A product of
small nonnegative smooth bumps, with the time bump even, is an
example. The class will be all bounded positive binary effects on
one canonical oscillator, not the full cone algebra.

\subsection{Mass-shell construction and strict mixedness}
Use the one-particle space with measure $dk/(4\pi\omega(k))$;
inner products are linear in their second argument and annihilators
are antilinear. Write $U_h(k)=\widehat h(\omega(k),k)$,
$u=U_f/\sqrt v$ and $M_2=\langle u,\omega^2u\rangle$.
Thus $\|u\|=1$, $\langle u,\omega u\rangle=\varepsilon$ and
$X=a_{\rm ph}^\dagger(u)+a_{\rm ph}(u)$, where the subscript denotes
the physical Fock operators. Smooth compact support and $m>0$
give finite mass-shell moments of every fixed order; in particular
$u,\omega u\in D(\omega^{1/2})$. The argument for positivity of
$v$ preceding \eqref{eq:cluster} also rules out an on-shell-null
smear in this class.

Set $g=-\partial_t f\in C_c^\infty(A)$. Integration by parts gives
$U_g=i\omega U_f$, so the physical conjugate is
\begin{equation}\label{eq:physicalP}
 P=\frac{\phi(g)}{2\sqrt v\,\varepsilon}
   =\frac{i a_{\rm ph}^\dagger(\omega u)-i a_{\rm ph}(\omega u)}
          {2\varepsilon}.
\end{equation}
Indeed $[X,\phi(g)]=2i\sqrt v\,\varepsilon$ by the CCR.
Equation \eqref{eq:physicalP} gives the exact canonical commutator
$[X,P]=i$ on the common field core, and the corresponding Weyl
relations hold in the regular representation. The vacuum
covariances (symmetrized for noncommuting variables) are
\begin{equation}\label{eq:localcov}
 \operatorname{Var}X=1,\qquad
 \operatorname{Cov}_{\rm sym}(X,P)=0,\qquad
 \operatorname{Var}P=\frac{M_2}{4\varepsilon^2}=\nu^2 .
\end{equation}
The cross covariance vanishes because
$\langle u,i\omega u/(2\varepsilon)\rangle=i/2$.
The variance of $\omega$ under the probability density
$|u(k)|^2dk/(4\pi\omega(k))$ is strictly positive: the continuous
density is nonzero on an open interval, and $\omega$ is
nonconstant on every open interval. Hence
\begin{equation}\label{eq:mixed}
 M_2>\varepsilon^2,\qquad
 \nu=\frac{\sqrt{M_2}}{2\varepsilon}>\frac12 .
\end{equation}
This proves strict mixedness of the local mode rather than assuming
a pure local oscillator.

The Weyl groups of $X,P$ commute with the spectral functions of
$Y_R$ by spacelike separation. In addition,
$\operatorname{Cov}_{\rm sym}(P,Y_R)=0$ exactly. One can see this
from the spacelike real Wightman kernel, invariant under
$(t,t')\mapsto(-t,-t')$, while $g(t,x)f_R(t',x')$ is odd under
that simultaneous reflection. Equivalently, reality and time
evenness of $f$ imply $|U_f(k)|^2$ is even in $k$; the real part of
the overlap of $i\omega u$ with $e^{-ikR}u$ vanishes.
Locality gives the commutator separately. For $a_1,a_2,t\in\mathbb R$
the centered Gaussian Weyl characteristic is consequently
\begin{equation}\label{eq:jointWeyl}
 \begin{split}
 &\langle\Omega,e^{i(a_1 X+a_2P)}e^{itY_R}\Omega\rangle\\
 &\hspace{1em}=
 \exp\left[-\tfrac12(a_1^2+\nu^2a_2^2+t^2+2a_1\rho_Rt)\right].
 \end{split}
\end{equation}
This is a hybrid quantum--classical characteristic, not a joint
probability law of the outcomes of $X$ and $P$.

Let $\mathcal M=\{e^{i(a_1X+a_2P)}:a_1,a_2\in\mathbb R\}''$.
It is the von Neumann algebra of a single nondegenerate regular
canonical pair in its Schr\"odinger representation with multiplicity;
equivalently, it is a type-I factor. Its explicit physical
factorization is given in Section~\ref{sec:physicalenergy}.
Both Weyl groups are localized in $A$, so
$\mathcal M\subset\mathcal A(A)$. No type-I representation is
assumed for the entire type-III local field algebra.

\subsection{Effect class and sharp statement}
Take any $E\in\mathcal M$, $0\le E\le I$, and prescribe exactly
$p=\langle\Omega,E\Omega\rangle\in(0,1)$. The binary L\"uders
Kraus operators are $K_+=\sqrt E$ and $K_-=\sqrt{I-E}$.
By locality,
\begin{equation}\label{eq:effectresponse}
 \langle W_R\rangle_+=\frac{\langle\Omega,E W_R\Omega\rangle}{p}.
\end{equation}
Thus only the effect matters for this conditional remote
expectation. Define $S_R^{\rm osc}(p)$ as the supremum of its
absolute value over these effects, with no energy hypothesis in
this definition. For a particular instrument whose branch vectors
have finite energy form, use the same energy contracts as before,
now defined directly on the field:
\begin{equation}\label{eq:branchenergy}
 \begin{aligned}
 E_+&=\|H^{1/2}K_+\Omega\|^2/p,\\
 E_-&=\|H^{1/2}K_-\Omega\|^2/(1-p),\qquad
 E_{\rm av}=pE_++(1-p)E_- .
 \end{aligned}
\end{equation}
No scalar Gaussian derivative formula is presumed for these
noncommuting instruments.

Set the strictly positive constants
\begin{equation}\label{eq:gain}
 s=1-\frac1{4\nu^2},\quad
 \lambda=\log\frac{\nu+1/2}{\nu-1/2},\quad
 G_\nu=\frac1{\sqrt{\nu\lambda s}},
 \qquad T=\log(1/p).
\end{equation}
Here $s\in(0,1)$ is a dimensionless covariance parameter, distinct
from the invariant distance used in Section~1. The clipping
function $F(z)=\sin(\min\{z,\pi/2\})$ for $z\ge0$ is unchanged.

\begin{theorem}[Sharp one-oscillator phase curve]\label{th:oscillator}
For the fixed physical pair \eqref{eq:physicalP}, along every joint
path $R\to\infty$, $p\to0$,
\begin{equation}\label{eq:sharp}
 \frac{S_R^{\rm osc}(p)}
 {e^{-\beta^2/2}F\bigl(\beta\rho_R G_\nu\sqrt{2T}\bigr)}
 \longrightarrow1 .
\end{equation}
Moreover $1<G_\nu<s^{-1/2}$. There is an asymptotically attaining
family of scaled rank-one effects on the oscillator factor (not
rank one on global Fock space), genuinely noncommuting with $X$,
at exact success $p$. Both L\"uders branches have finite
\emph{actual field} energy at finite $R,p$ in the asymptotic regime.
For this family,
\[
 E_+=O_f(1+T),\quad E_+\to\infty,\quad E_-\to0,\quad
 E_{\rm av}=O_f(p(1+T))\to0 .
\]
The same sharp phase curve therefore holds if the supremum is
restricted to effects with finite-energy branches and
$E_{\rm av}\le E_*$, for any fixed $E_*>0$.

This is not an extension of Theorem~\ref{th:conditional} to
noncommuting operations under a fixed normalized accepted-energy
ceiling. No such ceiling is imposed in \eqref{eq:sharp}.
\end{theorem}

We prove the full statement in the next sections. All constants
may depend on the fixed physical data, in particular $\nu$ and
$\lambda$. There is no uniformity in a limit of changing the mode.

\section{Two exact Gaussian representations of the effect problem}
\label{sec:representation}
\subsection{Conditional Gaussian state and a positive mixture}
The spectral outcome $Y_R=y$ has standard normal law. By
\eqref{eq:jointWeyl}, the conditional local state of $X,P$ has mean
$(\rho_R y,0)$ and covariance
$\operatorname{diag}(1-\rho_R^2,\nu^2)$.
For sufficiently large $R$, $\rho_R^2<s$ by
\eqref{eq:cluster}, so this covariance is physical. In fact a
pure squeezed state of covariance
$\operatorname{diag}(1/(4\nu^2),\nu^2)$ exists by canonical
rescaling of the oscillator ground state. Translating its position
by a Gaussian $z\mid y\sim N(\rho_R y,s-\rho_R^2)$ realizes
the conditional state as a positive mixture. This construction
has the asserted conditional Weyl characteristic; integrating it
against $e^{ity}d\gamma(y)$ recovers \eqref{eq:jointWeyl}
including the cross term. For each Weyl element uniqueness of the
Fourier transform identifies the finite complex spectral measure
of $Y_R$, and hence its integral against every bounded Borel
function. For such a fixed function the two functionals on
$\mathcal M$ are normal; linear combinations of the Weyl
operators are ultraweakly dense. Therefore equality holds for
every bounded oscillator effect, not just for Weyl observables.

Write $|z\rangle$ for the translated squeezed state and
$w_E(z)=\langle z|E|z\rangle\in[0,1]$. The joint classical
mixture variables obey $\operatorname{Var}z=s$ and
$\operatorname{Cov}(z,Y_R)=\rho_R$. Put
$\widetilde A_R=\exp[-\beta^2(1-\rho_R^2/s)/2]$.
With $\gamma_s$ the centered normal of variance $s$, we obtain
\begin{equation}\label{eq:mixture}
 \begin{split}
 p&=\int w_E(z)\,d\gamma_s(z),\\
 \langle W_R\rangle_+
 &=\frac{\widetilde A_R}{p}
   \int\sin(\beta\rho_R z/s)w_E(z)\,d\gamma_s(z).
 \end{split}
\end{equation}
This formula does not say that $E$ is a function of $X$.
With $L=\sqrt{2T}$, the Mills-bound argument from
Theorem~\ref{th:average} applied to $z/\sqrt s$ gives
\[
 S_R^{\rm osc}(p)\le\widetilde A_R\min\left\{
 1,F(\beta\rho_R L/\sqrt s)
       +\frac{\sqrt{2/\pi}\,\beta\rho_R}{\sqrt s\, L^2}\right\}.
\]
The commuting construction gives the lower coefficient one.
This would suffice to locate the order of the threshold, but the
upper coefficient $s^{-1/2}$ is not sharp. Not every measurable
weight in $[0,1]$ is the diagonal of a positive contraction in
these nonorthogonal squeezed states. It is necessary to retain
the operator constraint.

\subsection{Thermal purification and exact constrained states}
Introduce the canonical rescaling
$q=\sqrt\nu X$, $j=P/\sqrt\nu$, so $[q,j]=i$ and the
vacuum covariance is $\nu I$. Set $a=(q+ij)/\sqrt2$ and
$N=a^\dagger a$. In the number basis the reduced oscillator
density is
\begin{equation}\label{eq:thermal}
 \tau=(1-e^{-\lambda})e^{-\lambda N}.
\end{equation}
For example a circular Gaussian mixture of coherent amplitudes
of mean square $\nu-1/2$ has this covariance and Weyl
characteristic. Integrating each Poisson number weight against
the radial exponential density gives
$(\nu+1/2)^{-1}[(\nu-1/2)/(\nu+1/2)]^n$, proving
\eqref{eq:thermal} by uniqueness of the characteristic.
It is faithful and mixed.

Use a mathematical second oscillator with annihilator $b$,
number $M=b^\dagger b$ and canonical coordinates
$Q=(b+b^\dagger)/\sqrt2$ and $J=(b-b^\dagger)/(i\sqrt2)$.
With the same density $\tau$ on its number basis, a purification is
\begin{equation}\label{eq:purification}
 |\Psi\rangle=\sqrt{1-e^{-\lambda}}
       \sum_{n\ge0} e^{-\lambda n/2}|n\rangle_a|n\rangle_b.
\end{equation}
It is Gaussian, as follows from the two canonical transformed
annihilators proportional to $a-e^{-\lambda/2}b^\dagger$ and
$b-e^{-\lambda/2}a^\dagger$; both annihilate $\Psi$.
The series gives $\langle ab\rangle
=e^{-\lambda/2}/(1-e^{-\lambda})=\sqrt{\nu^2-1/4}$.
The two anomalous cross terms in $qQ$ therefore yield
\[
 \operatorname{Cov}(q,Q)=\nu\sqrt s,\quad
 \operatorname{Cov}(j,Q)=0,\quad \operatorname{Var}Q=\nu .
\]
For an independent standard normal $Z$, set
\[
 \widetilde Y_R=\frac{\rho_R}{\sqrt{\nu s}}Q
                         +\sqrt{1-\rho_R^2/s}\,Z .
\]
Its variance is one, its covariance with $X=q/\sqrt\nu$ is
$\rho_R$, and its covariance with $P=\sqrt\nu j$ is zero.
It commutes with the operated factor. Its Gaussian characteristic
with the local Weyl operators is precisely \eqref{eq:jointWeyl}.
The normality and Fourier uniqueness argument just given makes this
an exact representation of all relevant $E,Y_R$ expectations.
The auxiliary oscillator is not asserted to sit in $B_R$, nor is
its auxiliary homodyne variable an additional physical readout.

Taking the partial trace of \eqref{eq:purification} with an effect
on the first leg gives the exactly conditioned second-leg state
\begin{equation}\label{eq:sandwich}
 \sigma=\frac{\tau^{1/2}E^{\mathsf T}\tau^{1/2}}p,
 \qquad \operatorname{Tr}\sigma=1,\quad 0\le p\sigma\le\tau.
\end{equation}
The transpose is in the real number basis: matrix element $ij$
of the unnormalized state is $\sqrt{\tau_i\tau_j}E_{ji}$.
Conversely let $\sigma$ be positive of trace one with
$p\sigma\le\tau$. On the finite-number span the form
\[
 B(x,y)=p\langle\tau^{-1/2}x,\sigma^{\mathsf T}\tau^{-1/2}y\rangle
\]
is bounded between zero and the identity on the diagonal, because
$\tau$ is real diagonal and $p\sigma^{\mathsf T}\le\tau$.
Cauchy--Schwarz for this positive form gives a bounded extension
to a positive contraction $E$. Equality in \eqref{eq:sandwich}
then follows by evaluating all number-basis matrix elements.
This is an inverse-form construction on a dense domain, not an
assumption that $\tau^{-1/2}$ is bounded.

With $\kappa=\beta\rho_R/\sqrt{\nu s}$, integrating $Z$ yields the
exact optimization
\begin{equation}\label{eq:optimize}
 \begin{split}
 S_R^{\rm osc}(p)&=\widetilde A_R\,\mathcal U(T,\kappa),\\
 \mathcal U(T,\kappa)
 &=\sup_{\substack{\operatorname{Tr}\sigma=1\\
                    0\le\sigma\le e^T\tau}}
              |\operatorname{Tr}\sigma\sin(\kappa Q)|.
 \end{split}
\end{equation}
Parity leaves $\tau$ invariant and reverses $Q$, so the positive
signed supremum also gives the absolute supremum.
Note that $\widetilde A_R/e^{-\beta^2/2}\to1$ independently of $p$.
No energy cap or Gaussian restriction on the effect has entered
\eqref{eq:optimize}. The operator domination is exact, not a
mere moment constraint.

For completeness, a finite-$p$ variational prescription in this
unconstrained effect class follows by writing
$D_0=(\tau^{1/2}\sin(\kappa Q)\tau^{1/2})^{\mathsf T}$.
The signed numerator optimum is
$\inf_{b_0\in\mathbb R}\{b_0p+\operatorname{Tr}(D_0-b_0\tau)_+\}$.
Indeed the effect interval is weak-star compact and the two
trace-class objectives are normal. The constrained optimum as a
function of interior $p$ is concave and has a supporting slope
$b_0$. Maximizing the signed difference without the equality
constraint gives the trace of the positive part by spectral
calculus; the supporting slope gives equality. This is a
mathematical unconstrained optimizer statement, not a guarantee
that a finite-$p$ optimizer has finite field energy.

\section{Sharp all-effect converse and uniform relative control}
\label{sec:upper}
Put $L_q=\sqrt{2T/\lambda}$. For any $\sigma$ in
\eqref{eq:optimize} and integer $k\ge1$, positivity gives
directly from the thermal tail
\begin{equation}\label{eq:thermalTail}
 \operatorname{Tr}(\sigma\,1_{M\ge k})
 \le\min\{1,e^{T-\lambda k}\}.
\end{equation}
This does not require commutation of $\sigma$ with $M$.
Summing in $k$ from one, separating at $\lfloor T/\lambda\rfloor$,
yields $\operatorname{Tr}(\sigma M)\le T/\lambda+C_\lambda$.
As $Q^2+J^2=2M+1$ in form sense, the $Q$ distribution
has finite second moment and
$\operatorname{Tr}(\sigma Q^2)\le L_q^2+C'_{\lambda}$.
In particular $|\operatorname{Tr}\sigma\sin(\kappa Q)|
\le\kappa\sqrt{L_q^2+C'_{\lambda}}$, which controls vanishing
phases but is not sufficient by itself to give the clipping curve.

We need a sharp spectral edge for the ordinary $Q$ measurement.
Choose
\[
 \delta=T^{-1/4},\quad n=\lceil(1+\delta)T/\lambda\rceil,
 \quad \Pi_n=1_{M\le n},\quad B_T=\sqrt{1+2\delta}\,L_q.
\]
The discarded probability $t_n=\operatorname{Tr}\sigma(I-\Pi_n)$
is at most $e^{-\delta T}$ by \eqref{eq:thermalTail}. The two
off-diagonal blocks of $\sigma$ have trace norm bounded by
$\sqrt{t_n(1-t_n)}$, using
$\Pi_n\sigma^{1/2}\sigma^{1/2}(I-\Pi_n)$ and Hilbert--Schmidt
Cauchy--Schwarz. Therefore
\begin{equation}\label{eq:cutoffnorm}
 \|\sigma-\Pi_n\sigma\Pi_n\|_1\le t_n+2\sqrt{t_n}.
\end{equation}
On a vector supported in numbers at most $j_0$,
$Q=(b+b^\dagger)/\sqrt2$ increases the maximum number by at most
one and has norm at most $\sqrt{2(j_0+1)}$ times the vector norm.
Iteration gives
$\|Q^k\Pi_n\|\le[2(n+k)]^{k/2}$ for positive integer $k$.
Use $k=\lfloor\sqrt T\rfloor$. Spectral calculus for $Q$ gives
the retained (unnormalized) probability of $|Q|>B_T$ bounded by
\[
 \frac{\operatorname{Tr}(\Pi_n\sigma\Pi_n Q^{2k})}{B_T^{2k}}
 \le\left(\frac{2(n+k)}{B_T^2}\right)^k
 \le e^{-c T^{1/4}}
\]
for all sufficiently large $T$, with $c>0$ fixed. Indeed
$2(n+k)/B_T^2\le[1+\delta+\lambda(1+k)/T]/(1+2\delta)
\le1-c'\delta$. All moments on the truncated subspace exist.
Using \eqref{eq:cutoffnorm} to return to the full state yields
\begin{equation}\label{eq:edge}
 \Pr_\sigma(|Q|>B_T)\le\eta_T,
 \qquad
 \eta_T=e^{-c T^{1/4}}+e^{-\delta T}+2e^{-\delta T/2}
 \longrightarrow0 .
\end{equation}
This controls all positive contractions, including coherences
between number levels. We have not commuted the number cutoff with
the $Q$ spectral projection.

For explicit relative-error control, apply Cauchy--Schwarz
to the $Q$ spectral measure and the second moment:
\[
 \mathbb E_\sigma(|Q|-B_T)_+
 \le\sqrt{L_q^2+C'_\lambda}\,\sqrt{\eta_T}.
\]
Since $F$ is nondecreasing, 1-Lipschitz and concave with $F(0)=0$,
\[
 |\operatorname{Tr}\sigma\sin(\kappa Q)|
 \le F(\kappa B_T)+\kappa\sqrt{L_q^2+C'_\lambda}\sqrt{\eta_T}.
\]
Write $z=\kappa L_q$. For $0<z\le\pi/2$, $F(z)\ge2z/\pi$ and
$F(az)\le a F(z)$ for $a\ge1$. Thus
\begin{equation}\label{eq:upperrelative}
 \frac{\mathcal U(T,\kappa)}{F(z)}
 \le
 \sqrt{1+2\delta}
 +\tfrac\pi2\sqrt{1+C'_\lambda/L_q^2}\,\sqrt{\eta_T}.
\end{equation}
For $z\ge\pi/2$ the exact operator sine cap gives
$\mathcal U(T,\kappa)/F(z)\le1$. These are uniform relative
bounds; in particular there is no additive cutoff error divided
by an arbitrarily tiny phase. They prove the required upper
along every path, including oscillations and paths approaching
the saturation boundary from either side.

\section{Matching noncommuting effect at exact success}\label{sec:lower}
Let $\delta=T^{-1/4}$ as above, and choose
\begin{equation}\label{eq:coherent}
 \begin{gathered}
 n_-=\lfloor(1-\delta/2)T/\lambda\rfloor,\qquad
 x_0=\min\{(1-\delta)L_q,\pi/(2\kappa)\},\qquad
 \alpha=x_0/\sqrt2,\\
 |\psi\rangle=\frac{1_{M\le n_-}|\alpha\rangle}
                        {\|1_{M\le n_-}|\alpha\rangle\|}.
 \end{gathered}
\end{equation}
Here $|\alpha\rangle$ is the real-amplitude coherent vector of
the auxiliary oscillator; its $Q$ mean is $x_0$ and its variance
is $1/2$. The coherent number distribution is Poisson with mean
$\mu=\alpha^2\le(1-\delta)^2T/\lambda$.
For large $T$ the gap $n_--\mu\ge c_\lambda\delta T$ is uniform
including when clipping selects a much smaller $\mu$.
The choice $t=c\delta$ with sufficiently small fixed $c>0$ gives
by the Poisson exponential-moment bound
\[
 \Pr(K\ge n_-)
 \le\exp[-t(n_--\mu)+\mu(e^t-1-t)]
 \le e^{-c_\lambda'\delta^2T}.
\]
The last inequality uses the gap and the quadratic
$O(t^2)$ remainder, with $c$ small relative to the fixed constants.
Let $\chi=(I-1_{M\le n_-})|\alpha\rangle$ be the discarded vector.
The Poisson recursion
$\mathbb E[K1_{K>n_-}]=\mu\Pr(K\ge n_-)$ gives
\[
 \|\chi\|^2\le e^{-c_\lambda'\delta^2 T},\qquad
 \langle\chi,M\chi\rangle\le C T e^{-c_\lambda'\delta^2T}.
\]
By $Q^2\le2M+1$, both $\|Q\chi\|$ and $x_0\|\chi\|$ tend to zero
uniformly. Hence
\begin{equation}\label{eq:concentration}
 \|(Q-x_0)\psi\|
 \le\frac{1/\sqrt2+\|Q\chi\|+x_0\|\chi\|}
           {\|1_{M\le n_-}|\alpha\rangle\|}
 =O(1).
\end{equation}
This norm control, not small trace distance alone, is what is
needed when $\kappa L_q$ tends to zero.

The smallest thermal eigenvalue on the retained band is
$\tau_{\min}=(1-e^{-\lambda})e^{-\lambda n_-}$.
Its ratio to $p$ is at least
$(1-e^{-\lambda})e^{\delta T/2}\to\infty$. In particular
$p|\psi\rangle\langle\psi|\le\tau$. Define on the operated
oscillator, identifying the number bases,
\begin{equation}\label{eq:exacteffect}
 w=\tau^{-1/2}\overline\psi,\qquad
 E=p|w\rangle\langle w|=e|v_E\rangle\langle v_E|,
 \qquad v_E=w/\|w\|,\quad e=p\|w\|^2 .
\end{equation}
Conjugation is in the number basis; here the construction is real.
The inverse acts on a finite-number vector. We have
$e\le p/\tau_{\min}\to0$, so $E$ is a legal positive contraction
for all sufficiently large $T$. Exactly
$\operatorname{Tr}\tau E=p$ and \eqref{eq:sandwich} gives
$\sigma=|\psi\rangle\langle\psi|$.

This effect cannot be a multiplication operator of $X$:
if its one-dimensional nonzero range on the irreducible oscillator
space were invariant under all $e^{itX}$, $v_E$ would be a
normalizable position eigenvector. The Schr\"odinger position
operator has no such eigenvector. Thus the effect genuinely uses
the noncommuting canonical mode. In the global Fock representation
the projection is tensored with identity on the multiplicity
space; the global effect is not rank one.

By \eqref{eq:concentration}, the spectral Lipschitz bound yields
\[
 \langle\psi,\sin(\kappa Q)\psi\rangle
 \ge\sin(\kappa x_0)-C\kappa
 =F((1-\delta)z)-C\kappa .
\]
Concavity gives $F((1-\delta)z)\ge(1-\delta)F(z)$.
If $z\le\pi/2$, $\kappa/F(z)\le\pi/(2L_q)$;
if $z\ge\pi/2$, $\kappa/F(z)=\kappa$. Therefore the constructed
state gives
\begin{equation}\label{eq:lowerrelative}
 \frac{\langle\psi,\sin(\kappa Q)\psi\rangle}{F(z)}
 \ge1-\delta-C'(L_q^{-1}+\kappa).
\end{equation}
As $T\to\infty$ and $R\to\infty$, this bound tends to one
uniformly over the intervening regimes. Equations
\eqref{eq:upperrelative}--\eqref{eq:lowerrelative} (with the exact
sine cap) prove the ratio in \eqref{eq:sharp}:
$z=\beta\rho_R\sqrt{2T/(\nu s\lambda)}$ and
$\widetilde A_R/e^{-\beta^2/2}\to1$. No convergence of $z$ is
needed. It remains to verify the physical energy of the family,
rather than attributing an abstract oscillator number to the field.

\section{Full KG energy of the two physical L\"uders branches}
\label{sec:physicalenergy}
Consider the two-dimensional complex one-particle subspace
$\mathcal S=\operatorname{span}_{\mathbb C}\{u,\omega u\}$.
It has dimension two by \eqref{eq:mixed}. Its vectors lie in
the domain of the one-particle energy form. Define
\[
 u_c=\frac{\sqrt\nu u+\omega u/(2\varepsilon\sqrt\nu)}{\sqrt2},
 \qquad
 u_d=\frac{\sqrt\nu u-\omega u/(2\varepsilon\sqrt\nu)}{\sqrt2}.
\]
Equation \eqref{eq:physicalP} gives
$a=a_{\rm ph}(u_c)+a_{\rm ph}^\dagger(u_d)$. Since
$M_2=4\varepsilon^2\nu^2$, direct inner products yield
\[
 \|u_c\|^2=\nu+1/2=C^2,\quad
 \|u_d\|^2=\nu-1/2=D^2,\quad
 \langle u_c,u_d\rangle=0 .
\]
Take independent physical annihilators
$c=a_{\rm ph}(u_c/C)$ and $d=a_{\rm ph}(u_d/D)$. In the
two-mode physical sector define the complementary annihilator
$b$ by the finite Bogoliubov transform
\begin{equation}\label{eq:bogoliubov}
 \begin{aligned}
 a&=Cc+Dd^\dagger,& b&=Cd+Dc^\dagger,\\
 c&=Ca-Db^\dagger,& d&=Cb-Da^\dagger,\
 C^2-D^2&=1.&&
 \end{aligned}
\end{equation}
It preserves all the CCR and is invertible. It is implemented
unitarily on the finite two-mode Fock sector: the regular Weyl
representation remains irreducible because of invertibility,
so finite-dimensional canonical equivalence provides the $a,b$
number representation. In that representation the vector in
\eqref{eq:purification}, with $e^{-\lambda/2}=D/C$, is annihilated
by the physical $c,d$ by an index shift; the geometric tail
places it in their domains. The physical vacuum is the unique
joint zero vector up to phase. The factor over $\mathcal S^\perp$
is unchanged vacuum. This explicitly identifies the physical
one-mode factor and its multiplicity, and realizes the
purification for the energy calculation. The complementary
mode need not be local to $B_R$ and no identification with
the physical remote quadrature is used.

Let $N_{\rm ph}=c^\dagger c+d^\dagger d$ on the two-dimensional
physical sector. On the subspace $\mathcal F(\mathcal S)$
tensored with complement vacuum, the positive Hamiltonian form
satisfies
\begin{equation}\label{eq:formcomparison}
 mN_{\rm ph}\le H\le C_{\mathcal S}N_{\rm ph}
\end{equation}
in form sense, with $C_{\mathcal S}$ the norm of the compression
of the one-particle energy form to $\mathcal S$. It is finite
since $\mathcal S\subset D(\omega^{1/2})$ is finite dimensional.
On $n$-particle symmetric tensors over $\mathcal S$ the energy
form is the sum of $n$ one-particle forms, establishing the upper
without requiring $\omega\mathcal S\subset\mathcal S$. Orthogonal
particle sectors and the closedness of $H^{1/2}$ then give the
bound on the physical number form domain.

For $a,b$ finite-number vectors the inverse relations in
\eqref{eq:bogoliubov} give
\[
 \begin{split}
 \|c\xi\|^2+\|d\xi\|^2
 &\le2C^2(\|a\xi\|^2+\|b\xi\|^2)
       +2D^2(\|a^\dagger\xi\|^2+\|b^\dagger\xi\|^2)\\
 &\le 2(C^2+D^2)\langle\xi,(N+M+1)\xi\rangle.
 \end{split}
\]
The finite-number vectors lie in the domain of these linear
annihilator/creator combinations (equivalently on the common
finite-mode Schwartz core); the inequality extends by closedness
to finite $a,b$ number form. The direct relations similarly give
$N+M\le 2(C^2+D^2)(N_{\rm ph}+1)$ as forms. This verifies the
actual energy comparison; no equality between $H$ and an
assumed invariant oscillator Hamiltonian is used.

For \eqref{eq:exacteffect} the accepted vector, using the physical
purification, is exactly
\begin{equation}\label{eq:acceptvector}
 K_+\Omega
  =\sqrt e\,v_E\otimes\tau^{1/2}\overline{v_E}
       \otimes\Omega_{\mathcal S^\perp}
  =\sqrt p\,v_E\otimes\psi\otimes\Omega_{\mathcal S^\perp}.
\end{equation}
Both retained factors have number support at most $n_-$
and the normalized vector has $\langle N+M\rangle\le2n_-$.
Thus \eqref{eq:formcomparison} and the inverse number bound give
the true field form energy
\[
 E_+\le2 C_{\mathcal S}(C^2+D^2)(2n_-+1)=O_f(1+T).
\]
Also $x_0\to\infty$ on every path by \eqref{eq:coherent}.
Equation \eqref{eq:concentration} implies
$\langle\psi,Q^2\psi\rangle\ge(x_0-O(1))^2$ for large $x_0$,
so the auxiliary number expectation diverges.
The direct number bound and $H\ge m N_{\rm ph}$ imply
$E_+\to\infty$ for this family.

Writing $\Pi_E=|v_E\rangle\langle v_E|$ on the operated factor,
the reject Kraus operator is exactly
$K_-=I-d_e\Pi_E$, with $d_e=1-\sqrt{1-e}\le\sqrt e$.
The vector $\Pi_E\Omega$ belongs to the form domain by
\eqref{eq:acceptvector} and $e>0$. The vacuum has zero
normal-ordered energy, hence $H^{1/2}\Omega=0$.
Consequently the rejected vector is in the form domain and
\[
 \|H^{1/2}K_-\Omega\|^2
      =\frac{d_e^2}{e}\|H^{1/2}K_+\Omega\|^2
      =\frac{d_e^2}{e}\,pE_+ .
\]
The rejection probability is $1-p$, not $1-e$. With
\eqref{eq:branchenergy} we obtain
\begin{equation}\label{eq:oscenergy}
 E_-\le\frac{pE_+}{1-p},\qquad
 E_{\rm av}\le2pE_+=O_f(p(1+T))\longrightarrow0 .
\end{equation}
Both branches thus have finite actual energy at each finite
$R,p$ where the construction is used; outside the asymptotic
regime one may take $E=pI$ if an exact-$p$ instrument is desired.
The matching lower satisfies any fixed positive attempted-energy
cap eventually. The all-effect upper remains valid for that
restricted class. Equations \eqref{eq:sharp} and
\eqref{eq:oscenergy} do not imply a sharp law under a fixed
accepted-branch energy cap for the larger class.

\section{Strict enhancement and comparison of resource laws}
\label{sec:comparison}
Put $x=1/(2\nu)\in(0,1)$. From \eqref{eq:gain},
$\nu\lambda=\operatorname{atanh}(x)/x$ and $s=1-x^2$.
The integral of $1/(1-t^2)$ over $0<t<x$ gives the strict bounds
$x<\operatorname{atanh}(x)<x/(1-x^2)$. Hence
\begin{equation}\label{eq:strictgain}
 1<\nu\lambda,\qquad 0<\nu\lambda s<1,\qquad
 1<G_\nu<1/\sqrt s.
\end{equation}
This finishes the proof of Theorem~\ref{th:oscillator}.
The coefficient is strictly larger than the commuting coefficient
one, but strictly smaller than the relaxed mixture coefficient.
The dependence is on the actual mixedness of the fixed smear.

In particular for $\rho_R^2 T\to c\in(0,\infty)$, the full-mode
limit is $e^{-\beta^2/2}F(\beta G_\nu\sqrt{2c})$,
whereas the commuting attempted-energy limit is
$e^{-\beta^2/2}F(\beta\sqrt{2c})$.
The full-mode saturation constant is
$c_{\rm sat}=\pi^2/(8\beta^2G_\nu^2)$, strictly less than
$c_{\rm sat,comm}=\pi^2/(8\beta^2)$.
The limiting advantage is strict for every
$0<c<c_{\rm sat,comm}$ and the leading curves coincide at and
above commuting saturation. For $\rho_R^2T\to0$, the bias is
asymptotic to $\beta e^{-\beta^2/2}G_\nu\rho_R\sqrt{2T}$:
it is the linear coefficient that is improved, not the common
zero limit. For $\rho_R^2 T\to\infty$ it tends to
$e^{-\beta^2/2}$. The ratio theorem also covers moving phases
that do not converge.

The logarithmic rarity scale is unchanged:
$\rho_R^{-2}\sim (mR)e^{2mR}/C_f^2$.
A whole path has bias bounded away from zero if and only if
$\liminf\rho_R^2T>0$. This is a necessary lower scale on $T$,
not an upper restriction on rarity. Larger $T$ is permitted and
saturates the curve. The gain does not change vacuum clustering;
it follows from the exact thermal domination, the quadrature
edge $\sqrt{2T/\lambda}$ and the purification cross covariance.

For clarity, the four resource laws (including Section~\ref{sec:fixedaccepted}), all along $R\to\infty$,
$p\to0$, are summarized below. A commuting filter is always
understood as the original smooth positive binary Kraus class.
\begin{center}
\small
\begin{tabular}{@{}p{.29\linewidth}p{.28\linewidth}p{.34\linewidth}@{}}
\toprule
Operated class & Energy contract & Sharp asymptotic bias \\
\midrule
One commuting quadrature & $E_+\le E_*$ (optionally also $E_-$) &
$2\beta e^{-\beta^2/2}\sqrt{E_*/\varepsilon}\,\rho_R$ \\[3pt]
One commuting quadrature & $E_{\rm av}\le E_*$ &
$e^{-\beta^2/2}F(\beta\rho_R\sqrt{2T})$ \\[3pt]
One fixed canonical mode & All bounded effects; same result with
$E_{\rm av}\le E_*$ &
$e^{-\beta^2/2}F(\beta\rho_R G_\nu\sqrt{2T})$ \\
One fixed canonical mode & $E_+\le E_0$; both branch form energies finite &
$\beta e^{-\beta^2/2}\rho_R V(E_0)$ \\
\bottomrule
\end{tabular}
\end{center}
Each fixed cap in this table is strictly positive. The first
row remains a scalar-filter theorem. The fourth row uses the
variational boundary of Theorem~\ref{th:fixedaccepted};
its coefficient is strictly greater than the first row's
at equal positive caps.

Locality is exact in both instrument classes. For every bounded
$O\in\mathcal A(B_R)$, $K_\pm$ commute with $O$ and
\[
 K_+^\dagger O K_+ +K_-^\dagger O K_-=O .
\]
The nonselective remote vacuum restriction is unchanged; the
conditional statistics require a success flag. The binary
pointer block matrix
$\left(\begin{smallmatrix}K_+&-K_-\\K_-&K_+\end{smallmatrix}\right)$
is unitary because the two positive square roots commute and
their squares sum to $I$. It is an algebraic dilation, not a
specified dynamical apparatus. In particular the fixed
spacelike nonselective identity is not a proof of causal
implementability in arbitrary extended-region measurement
arrangements of the sort considered in \cite{fv,jubb}.
The remote-preparation setting of \cite{bkr} motivates using
vacuum correlations, but our single sine witness is not a
general state-fidelity task. Attempted field energy includes the
rejected branch but does not price microscopic control resolution,
a physical detector, or communication of the flag.

The finite-mode Gaussian machinery gives a model-specific
sharp enhancement, not a theorem for arbitrary local effects
in a type-III cone algebra, multiple modes, general remote
state norms, or an operational device. The derivation uses a
strictly mixed oscillator selected by a fixed physical smearing
and a fixed conjugate. The independent proof checks of its
thermal constraint, all-path number edge and field form domain
are incorporated above; this does not imply external peer review.
No signalling protocol or universal preparation-energy law is
claimed.

\section{A fixed accepted-energy ceiling for the physical oscillator}
\label{sec:fixedaccepted}

Theorem~\ref{th:oscillator} concerns the unrestricted effect class
(and also a fixed positive attempted-energy cap); its attaining
family has divergent normalized accepted energy. We now keep the
same massive model, fixed time-even smear, canonical pair
\eqref{eq:physicalP}, and remote sine, but impose a fixed cap on the
\emph{actual normalized accepted field energy}. The cap is denoted
by $E_0$, to distinguish it from the effect $E$. No new operated
factor, observable, or reference system is introduced.

Let $S_R^{\rm osc,cond}(p,E_0)$ be the supremum of
$|\langle W_R\rangle_+|$ over $0\le E\le I$ in $\mathcal M$,
at exact $p=\langle\Omega,E\Omega\rangle\in(0,1)$, with
both L\"uders vectors $K_+\Omega=\sqrt E\,\Omega$ and
$K_-\Omega=\sqrt{I-E}\,\Omega$ in $D(H^{1/2})$ and
$E_+\le E_0$, in the notation of \eqref{eq:branchenergy}.
The normalized accepted vector is
$\xi=K_+\Omega/\sqrt p$. As before, the absolute bias denotes
the sine expectation relative to the vacuum, and the probability
bias for $(I+W_R)/2$ is half as large.

\subsection{The restricted full-field form and the physical remote projection}

On the same physical two-dimensional one-particle space
$\mathcal S=\operatorname{span}_{\mathbb C}\{u,\omega u\}$ as in
Section~\ref{sec:physicalenergy}, define the Hermitian form
compression $G$ by
\[
 \langle v,Gz\rangle
 =\langle\omega^{1/2}v,\omega^{1/2}z\rangle,
 \qquad v,z\in\mathcal S .
\]
The fixed mass $m>0$ and finite mass-shell moments give
$mI\le G\le C_{\mathcal S} I$ and, importantly, $Gu=\omega u$:
the latter vector belongs to $\mathcal S$ and represents the
form against every $v\in\mathcal S$. This does not require
$\omega\mathcal S\subset\mathcal S$. Every accepted vector
lies in $\mathcal F(\mathcal S)\otimes\Omega_{\mathcal S^\perp}$.
On this subspace the \emph{actual} Hamiltonian form equals that of
$H_{\mathcal S}=d\Gamma(G)$ on $\mathcal F(\mathcal S)$:
on each symmetric $n$-particle sector the one-body form sum
restricts to the sum of $n$ copies of $G$, and orthogonal
particle sectors give the direct-sum form. In particular its
domain there is exactly the physical number form domain and
\eqref{eq:formcomparison} holds. Below the spectator vacuum is
suppressed. By the direct and inverse transforms
\eqref{eq:bogoliubov}, the form norms of $N_{\rm ph}+1$ and
$N+M+1$ are equivalent. These comparisons are used for domains
and approximation, not as replacements for the Hamiltonian cap.

Write $u_R=e^{-ikR}u$ and
\[
 w=\frac{\omega u}{2\varepsilon},\qquad
 r_0=\frac{M_2u-\varepsilon\omega u}{M_2-\varepsilon^2},
 \qquad \mathcal L= a_{\rm ph}^\dagger(r_0)+a_{\rm ph}(r_0).
\]
Here $r_0$ is a one-particle vector, not the double-cone radius
$r$ of Section~1. By \eqref{eq:mixed} the denominator is
strictly positive. Direct inner products give
\[
 \langle u,r_0\rangle=1,\quad
 \langle\omega u,r_0\rangle=0,\quad
 \|r_0\|^2=\frac{M_2}{M_2-\varepsilon^2}=\frac1s .
\]
The covariance and spacelike commutation arguments preceding
\eqref{eq:jointWeyl} give, respectively, the real and imaginary
parts of $\langle i w,u_R\rangle$ equal to zero. Thus
$\langle\omega u,u_R\rangle=0$ as a complex identity, and
$\langle u,u_R\rangle=\rho_R$ is real. These two equations in
$\mathcal S$ determine the exact physical orthogonal projection
\[
 \Pi_{\mathcal S}u_R=\rho_R r_0,\qquad
 \|(I-\Pi_{\mathcal S})u_R\|^2=1-\rho_R^2/s.
\]
In the Fock factorization, the Weyl operators of the two
orthogonal field pieces commute strongly, and the second piece
is in its vacuum on every accepted vector. Its vacuum Weyl
characteristic yields the exact identity
\begin{equation}\label{eq:fixedprojection}
 \langle W_R\rangle_+
 =\exp[-\beta^2(1-\rho_R^2/s)/2]\,
   \langle\xi,\sin(\beta\rho_R\mathcal L)\xi\rangle .
\end{equation}
This holds for arbitrary bounded positive oscillator effects,
not just functions of $X$. It is a physical Fock projection,
not an assertion that the auxiliary oscillator is a remote
laboratory readout.

Set $B=\langle r_0,G^{-1}r_0\rangle>0$. Diagonalizing $G$
and applying weighted Cauchy--Schwarz to the sum of the two
annihilator vectors gives
\[
 \|a_{\rm ph}(r_0)\xi\|^2
 \le B\|H_{\mathcal S}^{1/2}\xi\|^2 .
\]
The CCR gives the corresponding creator norm squared as this
annihilator norm squared plus $\|r_0\|^2$ for a unit vector.
By closure from the physical particle core these bounds hold
on the full energy form domain; in particular it lies in
$D(\mathcal L)$. For energy at most $E_0$,
\begin{equation}\label{eq:fixedmomentbounds}
 |\langle\xi,\mathcal L\xi\rangle|\le2\sqrt{B E_0},\qquad
 \|\mathcal L\xi\|^2\le4BE_0+2/s .
\end{equation}
The spectral estimate $|\sin z-z|\le z^2/2$ for real $z$,
\eqref{eq:fixedprojection}, and the moment bounds imply
\begin{equation}\label{eq:fixedexpansion}
 \langle W_R\rangle_+
 =\beta e^{-\beta^2/2}\rho_R
   \langle\xi,\mathcal L\xi\rangle
   +O_{f,\beta,E_0}(\rho_R^2).
\end{equation}
The error is uniform over the entire admissible effect class and
all $p$; in fact the estimate needs only the accepted vector's
energy bound. There is no loss by division by the rarity $p$.
The statement is additive for an individual signed response,
including one whose linear moment vanishes.

\subsection{The positive-filter variational boundary}

In the physical $a,b$ number representation
\eqref{eq:bogoliubov}, the vacuum is $\Psi$ from
\eqref{eq:purification}, with positive number weights
$\tau_j=(1-e^{-\lambda})e^{-\lambda j}$. Define a closed
real cone $\mathcal C_+$ of vectors $\xi=\sum_{i,j}\xi_{ij}
|i,j\rangle$ by the requirement that every finite principal
block of
\[
 A_{ij}=\xi_{ij}/\sqrt{\tau_j}
\]
be Hermitian positive semidefinite. Each such condition is
closed in Hilbert norm and the cone is additive and convex.
Here the array $A$ need not define a bounded operator or even
a self-adjoint infinite operator. Every bounded positive filter
$K$ on the operated factor has $K\Psi\in\mathcal C_+$.

Define the variational coefficient using the true restricted form,
\begin{equation}\label{eq:fixedvariational}
 V(E_0)=\max_{\substack{\xi\in\mathcal C_+,\ \|\xi\|=1\\
            \|H_{\mathcal S}^{1/2}\xi\|^2\le E_0}}
       |\langle\xi,\mathcal L\xi\rangle| .
\end{equation}
Only vectors in the energy form domain enter this definition.
The maximum is well-defined: the set is nonempty (it contains
$\Psi$), and is closed by form lower semicontinuity. The
positive mass gap bounds $N_{\rm ph}$ on the energy sublevel,
hence bounds the expectation of $N+M$ by the form comparison.
Finite-dimensional number cutoffs therefore have uniformly
small norm tails, proving norm compactness. The objective is
continuous on this set by \eqref{eq:fixedmomentbounds}: the
difference of two expectations is bounded by their norm distance
times the sum of the two $\mathcal L$ norms. Thus an optimizer
exists. The simultaneous number parity of the two modes
preserves the cone and the energy, and reverses $\mathcal L$.

\begin{theorem}[Fixed accepted field energy]\label{th:fixedaccepted}
For each fixed $E_0>0$ in the massive model above, along
\emph{every} joint path $R\to\infty$, $p\to0$,
\begin{equation}\label{eq:fixedlaw}
 \frac{S_R^{\rm osc,cond}(p,E_0)}{\rho_R}
 \longrightarrow \beta e^{-\beta^2/2}V(E_0).
\end{equation}
The coefficient is strictly larger than the sharp commuting
coefficient in Theorem~\ref{th:conditional} after removal of
the common factor $\beta e^{-\beta^2/2}\rho_R$:
\begin{equation}\label{eq:fixedstrict}
 2\sqrt{E_0/\varepsilon}< V(E_0)\le 2\sqrt{E_0 B}.
\end{equation}
The variational lower bound can be approached by bounded positive
finite-rank filters on the operated oscillator, scaled to exact
success $p$, with both actual L\"uders branch energies finite.
In particular, a strict improvement over the commuting leading
coefficient is attainable under the same accepted-energy cap.
For $E_0=0$, $S_R^{\rm osc,cond}(p,0)=0$ exactly.
\end{theorem}

\begin{proof}[Proof of the variational limit and upper bound]
Every admissible normalized accepted vector lies in
$\mathcal C_+$ and meets the energy constraint in
\eqref{eq:fixedvariational}. Equations
\eqref{eq:fixedmomentbounds} and \eqref{eq:fixedexpansion}
imply the upper bound in \eqref{eq:fixedstrict} and the upper
limit in \eqref{eq:fixedlaw}, independently of $p$.

For the lower limit, first prove an energy-form density statement.
If $\xi\in\mathcal C_+$ has finite $H_{\mathcal S}$ form energy,
let $P_n$ be the one-oscillator projection onto number levels
$0,\ldots,n$, and $A^{(n)}$ the finite principal block of $A$
extended by zero. It is a bounded positive finite-rank operator,
and
\begin{equation}\label{eq:fixedblock}
 A^{(n)}\Psi=(P_n\otimes P_n)\xi .
\end{equation}
By equivalence of the form norms above, $\xi$ has summable
number-weighted squared coefficients in the $a,b$ basis.
Consequently \eqref{eq:fixedblock} converges to $\xi$ in the
$N+M+1$ form norm, and hence in the actual $H_{\mathcal S}$
form norm. No passage through an arbitrary unbounded positive
operator is needed here.

Take a maximizing unit vector in \eqref{eq:fixedvariational}
with $E_0>0$. Its overlap with $\Psi$ is nonnegative real,
since $\langle\Psi,\xi\rangle=\sum_j\tau_j A_{jj}$, with
a convergent sum by Cauchy--Schwarz. If necessary, replace it
by $(\xi+\eta\Psi)/\|\xi+\eta\Psi\|$ for small $\eta>0$.
The denominator is larger than one, and
$H_{\mathcal S}^{1/2}\Psi=0$. A positive boundary energy
therefore decreases strictly, while the cone constraint is
preserved and the normalized vector converges in form norm as
$\eta\downarrow0$. A zero energy already has slack. Now
truncate by \eqref{eq:fixedblock} and normalize. With a
sufficiently large, fixed $n$ we obtain
$\chi=A^{(n)}\Psi/\sqrt{q_n}$, $q_n=\|A^{(n)}\Psi\|^2>0$,
having strictly sub-cap energy and absolute moment as close
as desired to $V(E_0)$. Form convergence and the field
bounds ensure convergence of the moments as well.

For all sufficiently small $p$, define the effect and its
positive square root by
\begin{equation}\label{eq:fixedexactp}
 E_p=\frac{p(A^{(n)})^2}{q_n},\qquad
 K_{+,p}=\sqrt{p/q_n}\, A^{(n)} .
\end{equation}
When $p\|A^{(n)}\|^2\le q_n$, this is a positive
contraction. The success probability is exactly $p$ and the
normalized accepted vector is exactly $\chi$ independent of
$p$. In particular the conditional second-leg density has
the exact domination in \eqref{eq:sandwich}, not just a
moment bound. The reject square root
$K_{-,p}=\sqrt{I-E_p}$ differs from $I$ by an operator
supported on the same finite $a$-number block. Acting on
$\Psi$, this difference has finite $a,b$ number support and
thus finite true field form energy. The vacuum part has zero
energy; both L\"uders branches are in the required form
domain, and $1-p>0$ is the rejected probability.

The chosen block is fixed for a prescribed accuracy,
independently of $R,p$. Equation~\eqref{eq:fixedexpansion}
therefore gives the lower limit on every joint path, taking
the approximation accuracy to zero after the liminf.
This proves \eqref{eq:fixedlaw}; no restriction on the ratio
of rarity and correlation scales has been used. At $E_0=0$
the mass gap forces the normalized accepted vector to be the
physical vacuum up to phase, and $E=pI$ realizes exact success
with both branches in vacuum. Hence the response is zero.
\end{proof}

\subsection{Strict noncommuting improvement at every positive cap}

The commuting optimum of Theorem~\ref{th:conditional} has
leading moment $2\alpha_0$, where
$\alpha_0=\sqrt{E_0/\varepsilon}$. One can see this directly
from Lemma~\ref{lem:energy}: the normalized accepted
$k(X)\Omega/\sqrt p$ has
\[
 |\langle X\rangle_+|
 =\left|2p^{-1}\int kk'\,d\gamma\right|
 \le 2\sqrt{E_0/\varepsilon}.
\]
The same Gaussian Sobolev bound holds for every nonnegative
bounded $k$ in the finite-energy commuting class, using
closedness and cutoff approximation. Since $X$ and
$\mathcal L$ commute and their joint vacuum Gaussian law has
$\operatorname{Var}X=1$ and covariance one, regression
gives $\langle\mathcal L\rangle_+=\langle X\rangle_+$.
The saturated exponential filters in the proof of
Theorem~\ref{th:conditional} approach $2\alpha_0$ at exact
small $p$ while satisfying the cap and both form domains.
Thus $2\sqrt{E_0/\varepsilon}$, with no factor-of-two
change of energy convention, is the comparator.

\begin{proof}[Proof of strictness in \eqref{eq:fixedstrict}]
For $\alpha>0$ and $t\ge0$, consider on the operated
oscillator the positive quadratic form
\[
 A_{\alpha,t}
 =e^{\alpha X/2}(I+tP^2)e^{\alpha X/2}.
\]
This is a device for constructing positive finite matrix
blocks, \emph{not} an admissible unbounded effect. On the
number basis its entries are defined by the inner products
of the vectors $e^{\alpha X/2}|j\rangle$ plus $t$ times
the inner products of their $P$ actions. Hermite
wavefunctions multiplied by a real linear exponential,
and their derivatives here, are square integrable.
Every finite principal matrix block is positive.
Since $[X,P]=i$, in the Schr\"odinger representation
on these columns
\[
 e^{\alpha X/2}P e^{-\alpha X/2}=P+i\alpha/2,qquad
 A_{\alpha,t}=[I+t(P+i\alpha/2)^2]e^{\alpha X}.
\]
Let $D(\alpha u)$ be the physical Weyl displacement, with
$D^\dagger a_{\rm ph}(v)D=a_{\rm ph}(v)+
\alpha\langle v,u\rangle$. Here $D$ denotes the
displacement operator in this argument, not the scalar
Bogoliubov coefficient of \eqref{eq:bogoliubov}.
The Gaussian identity $e^{\alpha X}\Omega=
e^{\alpha^2}D(\alpha u)\Omega$ and the real overlap
$\langle w,u\rangle=1/2$ give $D^\dagger PD=P$.
After dropping the common positive scalar $e^{\alpha^2}$,
the vector of the positive matrix is $\zeta=D(\alpha u)\eta$,
where
\begin{equation}\label{eq:fixedperturb}
 \begin{split}
 \eta&=[I+t(P+i\alpha/2)^2]\Omega\\
 &=[1+t(\|w\|^2-\alpha^2/4)]\Omega
    -t\alpha a_{\rm ph}^\dagger(w)\Omega
    -t(a_{\rm ph}^\dagger(w))^2\Omega .
 \end{split}
\end{equation}
The second line follows by the CCR from
$P=i(a_{\rm ph}^\dagger(w)-a_{\rm ph}(w))$.
In particular the one-particle coefficient is negative.
This vector is in the actual field form domain: $\eta$ has
finite physical particle support in $\mathcal S$, and its
finite Weyl displacement has finite physical number form.
To justify the matrix identification, project onto each
fixed $b$-number component. The projection commutes with
the operated oscillator spectral and polynomial actions,
and the resulting column is exactly the Hermite column
computed above, weighted by $\sqrt{\tau_j}$. Thus the
coefficients of $\zeta$ divided by $\sqrt{\tau_j}$ equal
the positive matrix entries up to the common positive
scalar. The normalized vector belongs to $\mathcal C_+$
whenever nonzero. No operation on $b$ or assumption of
an unbounded physical Kraus operator has been made.

Since $r_0\perp w$, the polynomial vector $\eta$ is in
the $w$-direction with vacuum in the $r_0$-direction.
Consequently $\langle\eta,\mathcal L\eta\rangle=0$
exactly. Displacement and $\langle r_0,u\rangle=1$
then imply
\begin{equation}\label{eq:fixedperturbmoment}
 \langle\zeta/\|\zeta\|,\mathcal L\zeta/\|\zeta\|\rangle
 =2\alpha .
\end{equation}
Thus varying $t$ at fixed $\alpha$ leaves the witness
moment unchanged, not merely to first order.

For the actual normalized accepted energy of this candidate,
write $\mathcal E(\alpha,t)=
\|H_{\mathcal S}^{1/2}\zeta\|^2/\|\zeta\|^2$.
The physical displacement identity in the compressed
Hamiltonian form is
\[
 D^\dagger H_{\mathcal S}D=H_{\mathcal S}
    +\alpha\bigl(a_{\rm ph}^\dagger(Gu)+a_{\rm ph}(Gu)\bigr)
    +\alpha^2\varepsilon I,qquad Gu=\omega u.
\]
It follows by expanding the normal-ordered quadratic
form; the number form comparison justifies the displacement
on the vectors above. At $t=0$, $\eta=\Omega$.
In differentiating the normalized Rayleigh quotient the
vacuum component of $\partial_t\eta$ cancels from
normalization. The two-particle component is orthogonal
to the energy-gradient vector, and the one-particle
component is $-\alpha w$. Therefore
\begin{equation}\label{eq:fixedderivative}
 \partial_t\mathcal E(\alpha,0)
 =2\operatorname{Re}\langle\alpha\omega u,-\alpha w\rangle
 =-\frac{\alpha^2 M_2}{\varepsilon}<0 .
\end{equation}
All these expressions are smooth near $(\alpha_0,0)$:
after removal of the coherent scalar the Rayleigh quotient
is a quotient of finite polynomial expressions in
$\alpha,t$ with nonzero denominator there.

For any fixed $E_0>0$ choose
\[
 \alpha(t)=\alpha_0+
       \frac{\alpha_0 M_2}{4\varepsilon^2}t .
\]
Then $\mathcal E(\alpha(0),0)=E_0$, and the derivative
of the energy along this path at zero is
\[
 \left.\frac{d}{dt}\mathcal E(\alpha(t),t)\right|_{t=0}
 =2\varepsilon\alpha_0
       \frac{\alpha_0M_2}{4\varepsilon^2}
   -\frac{\alpha_0^2M_2}{\varepsilon}
 =-\frac{\alpha_0^2M_2}{2\varepsilon}<0 .
\]
For some sufficiently small fixed $t>0$ the normalized
cone vector therefore has actual energy strictly below
$E_0$ and moment $2\alpha(t)>2\alpha_0$ by
\eqref{eq:fixedperturbmoment}. This proves strictness
in \eqref{eq:fixedstrict}. Applying the positive principal
block construction \eqref{eq:fixedblock} preserves both
strict inequalities for sufficiently large finite $n$;
\eqref{eq:fixedexactp} then gives a genuine same-cap
exact-$p$ instrument with finite branch form energies.
The nonzero finite-rank filter cannot commute with the
spectral algebra of $X$: on its irreducible oscillator
Schr\"odinger space this algebra is nonatomic multiplication,
and every nonzero multiplication operator has infinite
rank. Neither can the corresponding effect commute, since
then its positive square root would commute. Hence the
improvement is genuinely noncommuting.

The upper coefficient is consistent with the strict lower
one: Cauchy--Schwarz in the $G$ metric gives
$1=|\langle r_0,u\rangle|^2\le B\varepsilon$, with equality
only if $r_0$ is proportional to $Gu=\omega u$; that is
impossible since $r_0\ne0$ and $r_0\perp\omega u$.
We do not identify $2\sqrt{E_0 B}$ with the variational
maximum.
\end{proof}

\subsection{Scope of the fixed-cap resource law}

For every fixed positive cap, \eqref{eq:cluster} and
Theorem~\ref{th:fixedaccepted} give the same sharp
$\Theta(\rho_R)$ distance order as the commuting case, but
a strictly greater leading coefficient. No decrease of
$p$ can make the optimal conditional sine remain nonzero
as $R\to\infty$ at fixed accepted field energy. This
coefficient is a true Hamiltonian-constrained variational
boundary, not the factor $G_\nu$ of the unrestricted
rare-success phase law. Neither a closed expression for
$V(E_0)$ nor a uniform positive fractional gain as the cap
or the smear varies is asserted. The proof uses a fixed
mass $m>0$ and does not cover the massless theory, arbitrary
local algebras, extra operated factors, or different
Kraus implementations. The nonselective remote restriction
is unchanged by the same exact locality/completeness
identity of Section~\ref{sec:comparison}; the success
flag is needed for conditional statistics. There is no
apparatus-energy or signalling claim.

\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}